\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage[hidelinks,pdfauthor={requirebuzz},pdftitle={Cutoff profiles on vertex-transitive graphs}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\ct}{\mathrm{ct}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\eps}{\varepsilon}
\title{Cutoff profiles on vertex-transitive graphs\\[4pt]\large Two distances, one random walk}
\author{requirebuzz}
\date{17 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Every continuous total variation cutoff profile can occur on simple Cayley
graphs of elementary abelian $2$-groups. This answers Teyssier's
Question~5.5 affirmatively. On the same window we can prescribe any
continuous separation profile above it, with all nontrivial eigenvalues
of the walk tending to zero at any specified rate. A single random mark
per step controls two families of blocks, and three extra coordinates
remove the edge weights. At the square-root time scale the possible total
variation limits under a uniform absolute spectral gap are precisely
Gaussian mixtures of step profiles. On the macroscopic scale we give
an exact criterion for symmetric conjugation-invariant walks satisfying
a product condition, and realize every admissible curve at degrees
arbitrarily close to logarithmic in the number of vertices.
\end{abstract}

\section{The profile theorem}

Write $\pi$ for the uniform law on a finite group and $\mu_k$ for the
law of a walk from the identity after $k$ independent steps. Put
\[
 d(k)=\|\mu_k-\pi\|_{\tv}
      =\max_E(\mu_k(E)-\pi(E)),\qquad
 s(k)=1-\min_y\frac{\mu_k(y)}{\pi(y)} .
\]
These are total variation and separation, respectively. Both are
nonincreasing, and $d\le s$ since $\mu_k\ge(1-s(k))\pi$.
A subscript $\ct$ means that the law, not the distance, is averaged at
an independent Poisson time $N_t$ of mean $t$. This is unit-rate
continuous time. On a transitive graph the distances do not depend
on the starting vertex. For a symmetric walk let $\rho$ denote the
largest absolute eigenvalue on the orthogonal complement of constants.

Call a nonincreasing function on $\R$ with limits $1$ and $0$ at
$-\infty$ and $+\infty$ a profile. Teyssier
\cite[Theorem 1.6 and Question 5.5]{tey} realizes arbitrary continuous
profiles on general chains and asks whether vertex-transitive simple
random walks suffice.

\begin{theorem}\label{thm:profile}
Let $p\le q$ be profiles, $T_n\to\infty$, $0<w_n=o(T_n)$ and
$\eps_n>0$. There are finite connected simple Cayley graphs on
elementary abelian $2$-groups with $\rho_n\le\eps_n$ such that,
uniformly over all integers $k\ge0$,
\[
 d_n(k)=p((k-T_n)/w_n)+o(1),\qquad
 s_n(k)=q((k-T_n)/w_n)+o(1).
\]
If both profiles are continuous and $w_n/\sqrt{T_n}\to\infty$, the
same graphs satisfy, for each $c\in\R$,
\[
 (d_{n,\ct},s_{n,\ct})(T_n+cw_n)\longrightarrow(p(c),q(c)).
\]
\end{theorem}

In particular we can take $q=p$. We do not impose bounded degree.
Throughout, a simple Cayley graph uses a symmetric generating set,
with no identity, no multiplicities and equal probabilities.

\section{A finite construction with common witnesses}

\begin{lemma}\label{lem:program}
Let $K\ge3$ be integral. Suppose $a_j,b_j$ are nonincreasing in
$[0,1]$, equal to one at $j=0$, zero for $j\ge K$, and
\[
 a_j\le b_j,\qquad b_{2j}\le a_j .
\]
Set $A_k=a_k^k$, $B_k=b_k^k$ for $k\ge1$, and $A_0=B_0=1$.
For each $\eta>0$ there is a graph as in Theorem~\ref{thm:profile}
with $\rho\le\eta$ and two fixed events $E,F$, $\pi(F)>0$, such that
\begin{align*}
 \pi(E)&\le\eta,\quad \mu_k(E)\ge A_k-\eta,\quad
 \mu_k(F)/\pi(F)\le1-B_k+\eta &&(k\ge0),\\
 d(k)&\le A_k+\eta &&(k\ge2),\\
 s(k)&\le B_k+\eta &&(k\ge3).
\end{align*}
If $A_1=B_1=B_2=1$, the upper bounds hold for all $k$.
\end{lemma}

\begin{proof}
Rounding both sequences down to the same dyadic grid preserves the
inequalities and changes their powers by at most $K$ times the mesh.
We construct arbitrary accuracy for dyadic inputs, keeping $K$ fixed.

\paragraph{The weighted walk.}
Let $r=2^{-h}\downarrow0$. For each $0\le j<K$ introduce two blocks,
each with $M_j=\lceil r^{-j-1/2}\rceil$ coordinates. Coordinates of
type A are elementary abelian $2$-groups of order $Q_j$, chosen so that
$\sum_j M_j/Q_j=o(1)$; those of type B are bits. Denote the entire
product by $H$. A local step in a block adds independently in each
coordinate zero with probability $r$ and a uniform element otherwise.

At each step choose a fresh common uniform mark $U$ in $[0,1]$.
For block A at level $j$, take a local step if $U\le a_j$, and
otherwise add a uniform element of the entire block. For B use $b_j$.
All draws apart from the common mark are independent. The increment
law is dyadic since only comparisons with dyadic thresholds are used.

Conditional on the marks, the blocks are independent. With $W_k$ the
maximum mark by step $k$ ($W_0=0$), only blocks with threshold at
least $W_k$ remain local. All others are uniform. In a local block
the coordinate laws are $r^k\delta_0+(1-r^k)\pi_i$, where $\pi_i$
is coordinate-uniform. Thus a point $y$ nonzero in every coordinate
minimizes every conditional density with respect to uniform measure,
with factor $(1-r^k)^{M_j}$ per local block. Every nontrivial
character has conditional one-step expectation either zero or a
positive power of $r$, so $\rho\le r$.

\paragraph{Total variation.}
Let $E$ mean that some A coordinate is zero. Its stationary probability
is $o(1)$. For $k<K$, on $W_k\le a_k$ the A block at level $k$ has
an unrefreshed coordinate with probability at least
$1-\exp(-M_kr^k)\ge 1-\exp(-1/\sqrt r)$. The conditioning event has
probability $A_k$. Conversely, on $W_k>a_k$, all local A levels satisfy
$j<k$, so the chance of any unrefreshed A coordinate is at most
$2K\sqrt r$. All local B levels satisfy $j<2k$ by $b_{2k}\le a_k$.
Their conditional product law has chi-squared divergence from uniform
\[
 \prod_{j:\,\mathrm{B\ local}}(1+r^{2k})^{M_j}-1
 \le \exp(2K\sqrt r)-1.
\]
Its total variation is at most half the square root of this bound.
Conditioning on all marks and then averaging proves the upper bound
$A_k+o(1)$, also for $k\ge K$. Here and below all errors are uniform
over the indicated times.

\paragraph{Separation.}
For $k<K$, on $W_k\le b_k$ the B block at level $k$ makes the density
at $y$ at most $\exp(-1/\sqrt r)$, and otherwise the density there is
at most one. On $W_k>b_k$ all local levels of both types have $j<k$,
so every density is at least $1-4K\sqrt r$ by the product bound.
Averaging gives separation $B_k+o(1)$ with fixed witness $y$.

\paragraph{Removing weights.}
Represent the increment on $H$ as $h(u)$ for a uniform $u$ in a
finite field $\F_L$ of sufficiently large power-of-two order. On
$H\times\F_L^3$ use the generating set
\[
 \{(h(u),z,v,zv+u): u,v\in\F_L,\ z\in\F_L^\times\}.
\]
All elements are self-inverse and nonzero. The last three coordinates
recover $u,z,v$, so the projection has the required law. Pull back $E$
and set $F=\{y\}\times\F_L^3$ to retain both witnesses.

Given the full list of $u_i$, the slopes $z_i$ are independent uniform
nonzero elements and the $v_i$ are independent uniform field elements,
independent of the slopes. Given the slopes, if two differ then
the sums in the last two coordinates are uniform on $\F_L^2$ by rank
two. For two steps the exceptional probability is $1/(L-1)$, while
the slope sum has total variation at most $1/L$ from uniform by
contraction under convolution. This gives an $O(1/L)$ extra error
at two steps. For $k\ge3$, any specified slope sum occurs with unequal
slopes present with probability at least
\[
 \frac{1-1/(L-1)}{L-1}-\frac1{(L-1)^2}.
\]
Indeed the sum of the first $k-1$ slopes has maximal atom at most
$1/(L-1)$; solve for the last slope and subtract the probability that all
coincide. Thus the extra coordinates have conditional density at least
$1-O(1/L)$ everywhere. This gives both distance upper bounds by
mixing over the $u_i$: the conditional law dominates this multiple of
the uniform law, and the projected marginal is unchanged.

For a character nontrivial on the added factor use the additive
characters $w\mapsto(-1)^{\operatorname{Tr}(\alpha w)}$ of $\F_L$.
Averaging over $v$ annihilates the character unless
$\beta+\gamma z=0$, for the last two coefficients $\beta,\gamma$.
If one is nonzero this costs at most $1/(L-1)$; otherwise averaging
the nontrivial slope character gives the same absolute bound.
Characters on $H$ alone retain their eigenvalues. Taking $r$ small
and $L$ large also ensures connectedness and nonbipartiteness, since
$\rho<1$.
\end{proof}

\section{The cutoff window}

\begin{proof}[Proof of Theorem~\ref{thm:profile}]
Suppress $n$. Choose $h\to\infty$ with $hw=o(T)$.
For integers $|j-T|\le hw$ set
\[
 a_j=p((j-T)/w)^{1/T},\qquad b_j=q((j-T)/w)^{1/T}.
\]
Set both values to one on the left and zero on the right, taking
$K>T+hw$. Even if the interval contains no integer the rules make
sense. Since $2(T-hw)>T+hw$ eventually, $b_{2j}\le a_j$.
On the interval $j/T\to1$ uniformly and
$\sup_{0\le u\le1}|u^{j/T}-u|\to0$. Outside it the endpoint limits
apply. Now use Lemma~\ref{lem:program} with $\eta_n\to0$ no larger
than $\eps_n$. Finitely many initial graphs can be chosen arbitrarily
subject to the spectral bound, for instance complete graphs of
sufficiently large power-of-two order.

For \emph{any} independent nonnegative integer clock $N$, the distances
of the mixture equal
\begin{equation}\label{eq:clock}
 \E A_N+O(\eta),\qquad \E B_N+O(\eta),
\end{equation}
when $A_1=B_1=B_2=1$. Convexity gives the upper bounds and the fixed
events $E,F$ give the lower ones, using that the minimum density is at
most its average over $F$. At $t=T+cw$, $(N_t-T)/w\to c$ in probability
if $w/\sqrt T\to\infty$. Continuity gives the assertion.
\end{proof}

\paragraph{Bounded discrete centers.}
For total variation alone the integer centers in
\cite[Theorem 1.7]{tey} need not diverge. For fixed $T\ge2$ and
$w\to0$, use $a_j=b_j=1$ before $T$, $p(0)^{1/T}$ at $T$ and zero
after it. The two-step total variation bound suffices. For $T=1$,
include each nonidentity element of an elementary abelian $2$-group
of order $N$ independently with probability
$\delta=\max(1-p(0),N^{-1/4})$. Hoeffding's inequality and a union
bound over the characters give a choice with degree $\sim N\delta$
and $\rho=O(\sqrt{\log N}/(\delta\sqrt N))$. One-step total variation
is one minus degree divided by $N$. At two steps it is at most half
$\rho$ times the centered one-step density's $L^2(\pi)$ norm, hence
$O(\sqrt{\log N}/(\delta^{3/2}\sqrt N))=o(1)$. For arbitrary integer
centers, every subsequence contains a further subsequence with fixed
or diverging centers; applying this to the infimum error over eligible
graphs proves the assertion. Separation at one step is necessarily one
without loops.

\section{The square-root scale}

For any walk the total variation distances at two continuous times
differ by at most the total variation between the Poisson clocks.
For $t>0$ and $h\ge0$ this is at most
$h\max_j\Prob(N_t=j)=O(h/\sqrt{t})$: mix the telescoping bound for
integer shifts against an independent $N_h$ and use unimodality.
Thus a smaller window cannot have a nonconstant total variation limit.

\begin{theorem}\label{thm:critical}
Suppose the discrete chains are finite, reversible and transitive
with $\rho_n\le\rho_*<1$. For $T_n\to\infty$, the possible pointwise
limits of $d_{n,\ct}(T_n+c\sqrt{T_n})$ with endpoint values $1$ and
$0$ at infinity are exactly
\[
 p(c)=\int_{\R}\Phi(x-c)\,d\nu(x),
\]
where $\Phi$ is the standard normal distribution function and $\nu$
is a probability law. The law is unique and all these curves occur
on simple elementary abelian Cayley graphs with $\rho_n\to0$.
\end{theorem}

\begin{proof}
Write $T=T_n$. For the $k$-step density $f_k$ put
$F_k=\{f_k>T^2\}$. Then $\pi(F_k)\le T^{-2}$.
Choose $r=\lceil C\log T\rceil$ so that $\rho_*^rT=o(1)$.
The density restricted to $F_k^c$ has $L^2(\pi)$ norm at most $T$.
After $r$ further steps that part differs by $o(1)$ in total variation
from its mass times $\pi$, by spectral contraction after centering.
The other part contributes at most its mass. Hence
$\mu_k(F_k)\ge d(k+r)-o(1)$ uniformly. Taking the union of the
$F_k$ for $0\le k\le2T$ as a common witness costs $O(1/T)$ in
stationary mass. With $t=T+c\sqrt T$ we obtain
\[
 \E d(N_t+r)-o(1)\le d_{\ct}(t)\le\E d(N_t).
\]
Here $\Prob(N_t>2T)=o(1)$, and the expectation bounds differ by at
most $r\max_j\Prob(N_t=j)=o(1)$.

By Helly selection pass to a subsequence on which
$d(\max(0,\lfloor T+x\sqrt T\rfloor))$ converges at continuity
points of a nonincreasing $D(x)$. The Poisson central limit theorem
gives limit $\E D(c+Z)$ for $Z$ standard normal: couple the normalized
clocks by quantiles and squeeze by monotonicity at each continuity
point. The endpoint conditions force $D$ to equal, up to a null set,
a survival function, giving the displayed formula. This is the survival
function of $X-Z$ for $X\sim\nu$ independent of $Z$; the Gaussian
characteristic function has no zeros, so $\nu$ is unique. Conversely
use the discrete assertion of Theorem~\ref{thm:profile} with both
profiles the survival function of $\nu$, $w=\sqrt T$, and apply
\eqref{eq:clock} and the same normal convergence.
\end{proof}

\section{Macroscopic time}

Let $\gamma$ be the spectral gap of the unit-rate continuous walk,
i.e.\ the smallest positive eigenvalue of $I-P$ for an irreducible
symmetric transition matrix $P$.

\begin{theorem}\label{thm:macro}
Consider symmetric conjugation-invariant increment laws on finite
groups, with $T_n\to\infty$ and $\gamma_nT_n\to\infty$.
The possible pointwise limits $D(t)$ of $d_{n,\ct}(tT_n)$ for
$t>0$, subject to $D(0+)=1$, $D(\infty)=0$, are precisely the
functions into $[0,1]$ for which
\[
 R(t)=D(t)^{1/t}\quad\text{is nonincreasing}.
\]
This includes the specified values at jumps. Every such $D$ is
attained simultaneously for total variation and separation on simple
elementary abelian Cayley graphs with $\rho_n\to0$.
\end{theorem}

\begin{proof}
\emph{Necessity.} Fix $0<s<t$ with $D(t)>0$. Choose
$s<u<v<t$ with $u/v=k/m$ rational, $1\le k<m$.
Let $f$ be the density at time $vT_n$ and
\[
 L=\exp((t-v)\gamma_n T_n),\qquad A=\{f>L\}.
\]
The set $A$ is conjugation-invariant and $\pi(A)\le1/L$. The
centered part of $f\mathbf1_{A^c}$ has $L^2$ norm at most $\sqrt L$,
so after the remaining time its norm is at most $1/\sqrt L$. Thus the
probability $p_n$ of being in $A$ at $vT_n$ is at least $D(t)-o(1)$.

Split the time $vT_n$ into $m$ equal intervals, with independent
identically distributed increments $Y_1,\ldots,Y_m$. Write $P_0$
for their product law and $Q$ for the law conditional on the ordered
product belonging to $A$. Cyclic shifts conjugate the product, hence
preserve $Q$. For any cyclic interval $I$ of length $k$,
\[
 \KL(Q_I\Vert(P_0)_I)
 \le \frac{k}{m}\KL(Q\Vert P_0)=\frac uv\log(1/p_n).
\]
Indeed, expand the relative entropies for all $m$ intervals in
increasing order of the original indices. Each chain-rule term can
only increase on conditioning on \emph{all} preceding indices,
by convexity and the product reference law. Each index occurs $k$
times and cyclic symmetry makes all the left sides equal.

Let $g$ be the unconditional density of the product of the first $k$
increments, and $B=\{g>\sqrt L\}$. The $P_0$-probability that this
prefix product lies in $B^c$ and the full product in $A$ is at most
$\sqrt L\,\pi(A)$, by fixing the suffix and using right invariance
of $\pi$. The conditional probability $z_n$ of the prefix product
lying in $B$ therefore tends to one. If $b_n$ is its unconditional
probability, binary data processing gives
\[
 z_n\log(1/b_n)-h_2(z_n)\le (u/v)\log(1/p_n)
\]
where $h_2$ denotes binary entropy in nats. Since $\pi(B)\le1/\sqrt L$, monotonicity gives
$D(s)\ge\liminf_n d_{n,\ct}(uT_n)\ge D(t)^{u/v}$.
Take $u\downarrow s$, $v\uparrow t$ along admissible pairs.
This proves $R(s)\ge R(t)$ without assuming continuity.

\emph{Sufficiency.} Since $D(t)=R(t)^t$ is nonincreasing, enumerate
all positive rationals and all its jumps. For the first $\ell$ points
$x$ take disjoint small intervals about them with positive lower
endpoints. Within each set $a_j=b_j=R(x)^{1/T_n}$ whenever $j/T_n$
belongs to the interval. Fill the gaps monotonically, taking one to
the left and zero to the right. Then $b_{2j}\le a_j$, and for fixed
$\ell$ the first three values are one for large $n$. By Poisson
concentration $N_{xT_n}/T_n$ lies in the designated interval with
probability tending to one, and there the two powers tend in
probability to $R(x)^x=D(x)$. Lemma~\ref{lem:program} and
\eqref{eq:clock} give the result on this finite list. Let $\ell$
increase sufficiently slowly by diagonalization. Monotonicity and
rational approximation then give convergence at every remaining point.
\end{proof}

\section{Separation, degree and size}

\paragraph{Neither cutoff implies the other.}
Hermon, Lacoin and Peres \cite[Theorem 1.1 and Section 6]{hlp}
established nonimplication in both directions, including for lazy
walks on bounded-degree expanders. Here are transitive abelian examples,
with growing degree, for both the discrete and unit-rate walks.
By cutoff at time $T$ we mean convergence to one and zero at
$(1-\eps)T$ and $(1+\eps)T$ for every $0<\eps<1$, with outward
rounding in discrete time.

For integer $T\to\infty$, let $L=\lfloor3T/2\rfloor$ and fix $0<c<1$.
Put $u_j=\mathbf1_{\{j<T\}}$, $v_j=\mathbf1_{\{j<L\}}$, and
$h_j=1$ before $T$, $c^{1/T}$ from $T$ to $L-1$, and zero thereafter.
Apply Lemma~\ref{lem:program} with errors tending to zero, first to
$(a,b)=(u,h)$ and then to $(h,v)$. Both satisfy $b_{2j}\le a_j$.
In the first case total variation has cutoff at $T$; in the second
separation has cutoff at $L$. In each case the other distance tends
to $c^x$ at times $xT$, $1<x<3/2$, precluding cutoff at any center
since two such times of fixed ratio both have limits strictly between
zero and one. The continuous-time claims follow from \eqref{eq:clock}.

\begin{proposition}\label{prop:degree}
For any $c_m\to\infty$ with $\log c_m=o(m)$, every curve from
Theorem~\ref{thm:macro} occurs in continuous time on elementary abelian
Cayley graphs of order $2^m$ and degree asymptotic to $c_m\log(2^m)$,
with $\gamma_m T'_m\to\infty$ for the resulting time scale $T'_m$.
The two nonimplications above also hold at these degrees in continuous time.
\end{proposition}

\begin{proof}
Use the $\ell$th realizing graph as a slow factor, of dimension $h_\ell$,
degree $d_\ell$, gap at least $1/2$ and scale $T_\ell\to\infty$.
Let $\ell=\ell(m)\to\infty$ so slowly that $h_\ell=o(m)$ and
$d_\ell=o(c_m)$. For the fast factor of dimension $m-h_\ell$ draw
$D_m=\lfloor c_m\log(2^m)\rfloor$ independent uniform generators.
A repetition or zero has probability $O(D_m^2 2^{-(m-h_\ell)})=o(1)$.
Hoeffding's inequality and a union bound over characters show that
$\rho<1/2$ with high probability since $D_m/m\to\infty$.
Fix such a simple graph.

Use the disjoint union of the two generating sets, each acting on
one factor. Poisson splitting gives independent walks with rates
$\theta=d_\ell/(d_\ell+D_m)$ and $1-\theta$. Put $T'_m=T_\ell/\theta$.
Then $T'_m/m\to\infty$. For each fixed $x>0$ at time $xT'_m$
the maximal absolute deviation of the fast density from one is at most
$2^{m-h_\ell}\exp(-(1-\theta)xT'_m/2)=o(1)$ by Fourier expansion.
Thus both distances agree up to $o(1)$ with those on the slow factor
at time $xT_\ell$. The smaller rate-weighted gap is at least
$\theta/2$ eventually, proving the claim.
\end{proof}

This refines the range of possible curves rather than the existence
of counterexamples above logarithmic degree. Blachar, Hermon and Salez
\cite[Corollary 2 and Theorem 2]{bhs} prove cutoff under the product
condition at degree $O(\log |G|)$ on abelian Cayley graphs and give
counterexamples just above this scale. Under our endpoint assumptions
the time to total variation $1/4$ is comparable to $T_n$, so their
product condition holds. Cutoff then forces a step away from at most
one point, by passing to a subsequence with converging ratio of mixing
time to $T_n$. Proposition~\ref{prop:degree} does not assert a
uniform gap.

\begin{proposition}
In Theorem~\ref{thm:profile}, independently of the degree refinement,
one may also require
\[
 \frac{\log|G_n|}{T_n\log |S_n|}\longrightarrow1
\]
for the group $G_n$ and generating set $S_n$.
\end{proposition}

\begin{proof}
The upper limit is at most one for any such family, since the support
after $k$ steps has size at most $|S_n|^k$ and total variation tends to
zero at $k=\lceil(1+\eps)T_n\rceil$ for each fixed $\eps>0$.

Choose an integer $J\sim T$ strictly before the interval in the proof
of Theorem~\ref{thm:profile}. For all $k<J$ the target powers are one.
Choose $s\gg J^2$ (meaning $J^2/s\to0$), a power of two $p\ge s$,
and then a much larger power of two $Q$. In $\F_Q$ take distinct
$x_1,\ldots,x_s$, and in $\F_p$ take distinct $u_1,\ldots,u_s$.
Put $V_i=(1,x_i,\ldots,x_i^{J-1})$. The added group is
$\F_Q^J\times\F_p^3$ with generating set
\[
 \{(zV_i,t,v,tv+u_i):1\le i\le s,\ z\in\F_Q,\ v\in\F_p,\
 t\in\F_p^\times\}.
\]
The tags recover $i$ and the first coordinate recovers $z$.
With probability $1-O(J^2/s)$ the first $J$ indices are distinct.
Conditional on such indices the body is exactly uniform by Vandermonde
invertibility, independently of the tags, whose conditional density
is at least $1-O(1/p)$ by the proof of Lemma~\ref{lem:program}.
Thus separation is $o(1)$ from step $J$ onward. Nontrivial body-only
characters average to at most $(J-1)/s$ by averaging over $z$ and
counting roots of a nonzero polynomial of degree at most $J-1$.
Characters nontrivial on the tags give at most $1/(p-1)$ in absolute
value as before. Choose $s,p$ large enough for the requested spectral
bound as well.

Now take the product of the generating sets, moving both walks
independently at each discrete step. Absolute spectral radii are
bounded by their maximum, and projection retains the fixed witnesses
for every time. Before $J$ the original lower bounds suffice. From
$J$ on, the extra error in both upper bounds is at most the added
factor's separation, so the clock argument still applies.
The added order is $Q^Jp^3$ and the added degree is $Qsp(p-1)$.
Choosing $\log Q$ to dominate the logarithms of the original order
and degree and $\log(sp)$ by a diverging factor gives the stated ratio.
\end{proof}

\bigskip
\noindent AI tools used: ChatGPT
\end{document}